\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}

\newcommand{\ind}{\mathcal{I}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\fc}{\operatorname{fundCircuit}}
\newcommand{\sd}{\triangle}

\title{Edmonds' Matroid Intersection Theorem, Exchange Graphs, and Min--Max Duality in Lean 4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a complete, self-contained, zero-import Lean~4.37.1 formalization
(\texttt{MatroidIntersection.lean}, namespace \texttt{MatroidIntersection},
2{,}301 lines, 104{,}640 bytes) of Edmonds' Matroid Intersection Theorem, its
auxiliary exchange graph construction, and its min--max duality characterization,
together with an application to K\H{o}nig's bipartite matching theorem and a
kernel-verified concrete witness. Working solely over the Lean~4 core library
with no Mathlib dependencies, no \texttt{sorry}, no \texttt{native\_decide},
and no custom axioms, we machine-check: (i)~a Boolean-indicator library of
finite subsets on \texttt{Fin n} with cardinality, swap, union--intersection,
and set-difference identities; (ii)~finite matroids specified by the
independent-set axioms, the rank function defined via bounded maximization,
rank monotonicity, unit-increment, the independence characterization
$\ind(I) \iff \rk(I) = |I|$, basis extension, and rank submodularity;
(iii)~circuits, fundamental circuits, uniqueness of the circuit in
$I \cup \{e\}$, the Strong Exchange Lemma, and circuit elimination;
(iv)~the directed exchange graph $D_{M_1,M_2}(I)$ and equivalence between
augmenting paths and directed reachability from $X_1$ to $X_2$;
(v)~weak duality $|I| \le r_1(U) + r_2(E \setminus U)$ and exact dual
certificate extraction via the set of vertices able to reach $X_2$ when no
augmenting path exists;
(vi)~the Unique Matching Lemma and chordless (shortest) augmenting path
flipping proving that $I \sd V(p)$ remains commonly independent with
cardinality $|I| + 1$;
(vii)~Edmonds' Matroid Intersection Theorem establishing the existence of a
dual-certified optimal pair $(I, U)$; and
(viii)~partition matroids with their exact rank formula, K\H{o}nig's theorem
as a direct corollary, and a concrete 6-edge bipartite witness verified
directly in the Lean kernel. All 30 audited declarations compile with exit
code~0, zero warnings, and depend solely on the standard Lean axioms
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
\end{abstract}

\section{Introduction}

Edmonds' Matroid Intersection Theorem~\cite{edmonds1970submodular} is a
cornerstone of combinatorial optimization, unifying bipartite matching,
arborescence packing, graphic-matroid intersection, and common transversals
under a single min--max duality principle. Given two matroids
$M_1 = (E, \ind_1)$ and $M_2 = (E, \ind_2)$ on a common finite ground set $E$
with rank functions $r_1$ and $r_2$, the theorem asserts that
\begin{equation}\label{eq:minmax}
  \max_{I \in \ind_1 \cap \ind_2} |I|
  \;=\;
  \min_{U \subseteq E} \bigl(r_1(U) + r_2(E \setminus U)\bigr).
\end{equation}
Unlike single-matroid optimization, where the greedy algorithm succeeds,
maximum common independent sets require an augmenting-path algorithm over a
directed \emph{exchange graph} encoding single-element swaps in both matroids
simultaneously~\cite{edmonds1979matroid,schrijver2003combinatorial,oxley2011matroid}.

This paper documents a fully self-contained, zero-import formalization of
\eqref{eq:minmax} and its supporting theory in Lean~4.37.1. Rather than
importing Mathlib's finite-set or matroid hierarchy, we construct every layer
from scratch over the Lean core library: finite subsets on \texttt{Fin n},
rank and submodularity theory, fundamental circuits, exchange graphs, the
triangular Unique Matching Lemma for chordless augmenting paths, Edmonds'
min--max theorem, partition matroids, K\H{o}nig's theorem, and a concrete
6-edge witness verified in the kernel without \texttt{native\_decide}.

\subsection{Contributions and Structure}

The formalization in \texttt{MatroidIntersection.lean} is organized into nine
sequential sections (summarized in Table~\ref{tab:sections}):
\begin{enumerate}
  \item \textbf{Finite sets on \texttt{Fin n}.} Boolean indicator functions
    \texttt{FinSet n := Fin n -> Bool} with extensionality, set algebra,
    list conversion, and exact cardinality identities proved over arbitrary
    lists without duplicates.
  \item \textbf{Finite matroids and rank theory.} The structure
    \texttt{FinMatroid n}, bounded maximum search \texttt{findMax}, rank,
    basis existence, monotonicity, unit-increment, independence-versus-rank
    characterization, basis extension, maximality, and submodularity.
  \item \textbf{Circuits and fundamental circuits.} Inclusion-minimal
    dependent sets, a direct characterization of \texttt{fundCircuit}, the
    Strong Exchange Lemma, uniqueness of the circuit inside $I \cup \{e\}$,
    and the Circuit Elimination Lemma.
  \item \textbf{Exchange graph.} Source set $X_1$, sink set $X_2$, directed
    exchange edges, inductive reachability, directed path lists, and the
    equivalence between augmenting paths and reachability.
  \item \textbf{Weak duality and dual witness.} Proof that every common
    independent set satisfies $|I| \le r_1(U) + r_2(E \setminus U)$, and
    exact dual-certificate construction from the backward-reachable set $U$
    of $X_2$ when no augmenting path exists.
  \item \textbf{Chordless augmenting path flip.} Extraction of shortest
    augmenting paths, derivation of odd length, nodup, parity alternation,
    uniqueness of $X_1$/$X_2$ endpoints, and chordlessness; the triangular
    Unique Matching Lemma; and exact symmetric-difference augmentation.
  \item \textbf{Edmonds' Matroid Intersection Theorem.} Strong induction on
    $n - |I|$ producing a dual-certified optimal pair $(I, U)$ satisfying all
    four clauses of min--max optimality.
  \item \textbf{Partition matroids and K\H{o}nig's theorem.} Construction of
    \texttt{partitionMatroid}, exact rank formula as image cardinality, and
    the derivation of K\H{o}nig's theorem for finite bipartite graphs.
  \item \textbf{Kernel-verified concrete witness.} An explicit 6-edge
    bipartite graph on $4 + 4$ vertices with an optimal matching of size~3,
    a tight vertex cover of size $2 + 1 = 3$, and exact rank witness
    $r_1(U) = 2$, $r_2(E \setminus U) = 1$.
\end{enumerate}

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}clrr@{}}
\toprule
Section & Topic & Start line & End line \\
\midrule
1 & Finite subsets on \texttt{Fin n} (\texttt{FinSet}) & 21 & 447 \\
2 & Finite matroids and rank theory (\texttt{FinMatroid}) & 448 & 655 \\
3 & Circuits and fundamental circuits (\texttt{fundCircuit}) & 656 & 933 \\
4 & Exchange graph (\texttt{ExchangeEdge}, \texttt{IsAugPath}) & 934 & 1018 \\
5 & Weak duality and dual certificate & 1019 & 1119 \\
6 & Chordless augmenting path flip & 1120 & 1951 \\
7 & Edmonds' Matroid Intersection Theorem & 1952 & 1999 \\
8 & Partition matroids and K\H{o}nig's theorem & 2000 & 2196 \\
9 & Concrete 6-edge witness (kernel-verified) & 2197 & 2301 \\
\bottomrule
\end{tabular}
\caption{Organization of \texttt{MatroidIntersection.lean} (2{,}301 lines,
104{,}640 bytes, zero imports).}
\label{tab:sections}
\end{table}

\section{Finite Subsets and Matroid Rank Theory}

\subsection{Boolean-Indicator Finite Sets}

We represent subsets of $E = \mathrm{Fin}\,n$ as functions
\texttt{FinSet n := Fin n -> Bool}. Extensionality follows directly from
\texttt{funext}. Basic operations (\texttt{empty}, \texttt{univ},
\texttt{singleton}, \texttt{insert}, \texttt{erase}, \texttt{union},
\texttt{inter}, \texttt{sdiff}, \texttt{compl}, \texttt{symmDiff}, and
\texttt{ofList}) are pointwise Boolean functions, while \texttt{Subset A B}
states $\forall x,\, A(x) = \mathrm{true} \Rightarrow B(x) = \mathrm{true}$.
Cardinality is defined as
\[
  |A| = \operatorname{card}(A) := \bigl|(\mathrm{List.finRange}\;n).\mathrm{filter}\;A\bigr|.
\]
By first establishing parametric lemmas for \texttt{countOn L A} over any
duplicate-free list $L$, we derive all standard identities in a uniform way:
monotonicity, $|A \cup \{e\}| = |A| + 1$ for $e \notin A$,
$|A \setminus \{e\}| + 1 = |A|$ for $e \in A$, swap preservation
$|(A \setminus \{y\}) \cup \{x\}| = |A|$, inclusion--exclusion
$|A \cup B| + |A \cap B| = |A| + |B|$, partitioning
$|A \setminus B| + |A \cap B| = |A|$, complementation
$|A| + |E \setminus A| = n$, and the pigeonhole-style antisymmetry lemma
\texttt{eq\_of\_subset\_card\_ge} ($A \subseteq B \land |B| \le |A| \Rightarrow A = B$).

\subsection{Independent-Set Axioms and Rank}

\begin{definition}
A \emph{finite matroid} $M$ on $\mathrm{Fin}\,n$ (\texttt{FinMatroid n})
consists of a predicate $\ind : \mathrm{FinSet}\,n \to \mathrm{Prop}$ satisfying:
\begin{enumerate}
  \item \emph{Non-emptiness} (\texttt{empty\_indep}): $\ind(\emptyset)$.
  \item \emph{Hereditary property} (\texttt{indep\_subset}): if $\ind(J)$ and
    $I \subseteq J$, then $\ind(I)$.
  \item \emph{Augmentation / exchange} (\texttt{exchange}): if $\ind(I)$,
    $\ind(J)$, and $|I| < |J|$, then there exists $e \in J \setminus I$ such
    that $\ind(I \cup \{e\})$.
\end{enumerate}
\end{definition}

Rather than enumerating all $2^n$ subsets of $E$, we define a bounded
classical maximization operator \texttt{findMax p k} returning the largest
$j \le k$ satisfying $p(j)$ (or $0$ if none exists), using
\texttt{Classical.propDecidable}. Three short induction lemmas establish
$\mathrm{findMax}\,p\,k \le k$, $p(0) \Rightarrow p(\mathrm{findMax}\,p\,k)$,
and $j \le k \land p(j) \Rightarrow j \le \mathrm{findMax}\,p\,k$. Setting
\[
  \rk_M(S) := \mathrm{findMax}\bigl(k \mapsto \exists I \subseteq S,\;
  \ind_M(I) \land |I| = k\bigr)\;n
\]
yields the complete rank API cleanly and with minimal boilerplate.

\begin{theorem}[Rank Properties and Submodularity]
For every finite matroid $M$ on $\mathrm{Fin}\,n$ and all subsets
$A, B, I, S \subseteq \mathrm{Fin}\,n$ and elements $e \in \mathrm{Fin}\,n$:
\begin{enumerate}
  \item \emph{Basis existence} (\texttt{exists\_basis}): there exists
    $B \subseteq S$ with $\ind_M(B)$ and $|B| = \rk_M(S)$.
  \item \emph{Monotonicity} (\texttt{rank\_mono}): $A \subseteq B \Rightarrow
    \rk_M(A) \le \rk_M(B)$.
  \item \emph{Unit increment} (\texttt{rank\_insert\_le}):
    $\rk_M(A \cup \{e\}) \le \rk_M(A) + 1$.
  \item \emph{Independence characterization} (\texttt{indep\_iff\_rank\_eq}):
    $\ind_M(I) \iff \rk_M(I) = |I|$.
  \item \emph{Basis extension} (\texttt{extend\_to\_basis}): if $I \subseteq S$
    and $\ind_M(I)$, then there exists a basis $B$ of $S$ with $I \subseteq B$.
  \item \emph{Maximality} (\texttt{rank\_eq\_card\_of\_maximal}): if
    $I \subseteq S$, $\ind_M(I)$, and $\neg \ind_M(I \cup \{e\})$ for every
    $e \in S \setminus I$, then $\rk_M(S) = |I|$.
  \item \emph{Submodularity} (\texttt{rank\_submodular}):
    $\rk_M(A \cup B) + \rk_M(A \cap B) \le \rk_M(A) + \rk_M(B)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch for submodularity]
Choose a basis $I_{AB}$ of $A \cap B$ and extend it via
\texttt{extend\_to\_basis} to a basis $I_U$ of $A \cup B$. The restrictions
$I_U \cap A$ and $I_U \cap B$ are independent subsets of $A$ and $B$,
respectively, so $|I_U \cap A| \le \rk_M(A)$ and
$|I_U \cap B| \le \rk_M(B)$. Their union equals $I_U$, while their intersection
contains $I_{AB}$ and is an independent subset of $A \cap B$, so its
cardinality equals $\rk_M(A \cap B)$. Inclusion--exclusion completes the proof.
\end{proof}

\section{Circuits and Fundamental Circuits}

A subset $C \subseteq \mathrm{Fin}\,n$ is a \emph{circuit} of $M$
(\texttt{isCircuit M C}) if $\neg \ind_M(C)$ and $\ind_M(C \setminus \{e\})$
for every $e \in C$. By strong induction on cardinality
(\texttt{exists\_circuit\_subset}), every dependent set contains a circuit.

To streamline both the Strong Exchange Lemma and the augmenting-path proof, we
define the \emph{fundamental circuit} directly via the classical Boolean
wrapper \texttt{propBool}:
\[
  \fc_M(I, e) := \{e\} \cup \bigl\{f \in I \;\big|\;
  \ind_M\bigl((I \setminus \{f\}) \cup \{e\}\bigr)\bigr\}.
\]
Under this definition, containment $\fc_M(I, e) \subseteq I \cup \{e\}$,
self-membership $e \in \fc_M(I, e)$, and the Strong Exchange Lemma are
immediate.

\begin{lemma}[Strong Exchange and Uniqueness]
Let $I$ be independent in $M$ and let $e \notin I$.
\begin{enumerate}
  \item (\texttt{fundCircuit\_strong\_exchange}) If $f \in \fc_M(I, e)$ and
    $f \ne e$, then $\ind_M\bigl((I \setminus \{f\}) \cup \{e\}\bigr)$.
  \item (\texttt{fundCircuit\_unique}) If $C$ is any circuit of $M$ with
    $C \subseteq I \cup \{e\}$, then $C = \fc_M(I, e)$.
  \item (\texttt{fundCircuit\_isCircuit}) If $\neg \ind_M(I \cup \{e\})$, then
    $\fc_M(I, e)$ is a circuit (the unique circuit contained in $I \cup \{e\}$).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch for uniqueness]
Since $I$ is independent and $C \subseteq I \cup \{e\}$ is dependent, $e \in C$.
For $f \in C \setminus \{e\}$, we have $f \in I$; the set $C \setminus \{f\}$
is independent and contained in $J := (I \setminus \{f\}) \cup \{e\}$. Extend
$C \setminus \{f\}$ to a basis $K$ of $J$. If $|K| < |I|$, exchange between
$K$ and $I$ yields $g \in I \setminus K$ with $K \cup \{g\}$ independent.
We cannot have $g = f$ (since then $C \subseteq K \cup \{f\}$ would be
independent) and we cannot have $g \ne f$ (since then $g \in J$ would violate
maximality of $K$ in $J$). Thus $|K| = |I| = |J|$, so $K = J$ and $J$ is
independent, placing $f \in \fc_M(I, e)$. Conversely, if $f \in I \setminus C$
and $J = (I \setminus \{f\}) \cup \{e\}$ were independent, then $C \subseteq J$
would contradict dependence of $C$.
\end{proof}

We also formalize the \emph{Circuit Elimination Lemma}
(\texttt{circuit\_elimination}): if $C_1 \ne C_2$ are distinct circuits sharing
an element $e$, then $(C_1 \cup C_2) \setminus \{e\}$ contains a circuit. The
proof uses rank submodularity on $C_1$ and $C_2$ together with the independence
of $C_1 \cap C_2$ (since $C_1 \not\subseteq C_2$).

\section{The Exchange Graph and Weak Duality}

Fix two finite matroids $M_1, M_2$ on $\mathrm{Fin}\,n$ and a common
independent set $I$. Define the source and sink sets:
\[
  X_1 := \{e \notin I \mid \ind_{M_1}(I \cup \{e\})\},
  \qquad
  X_2 := \{e \notin I \mid \ind_{M_2}(I \cup \{e\})\}.
\]
The directed edge relation \texttt{ExchangeEdge M1 M2 I u v} holds if and
only if either:
\begin{itemize}
  \item ($M_1$-edge) $u \in I$, $v \notin I$, and
    $\ind_{M_1}\bigl((I \setminus \{u\}) \cup \{v\}\bigr)$ (equivalently,
    $u \in \fc_{M_1}(I, v) \setminus \{v\}$); or
  \item ($M_2$-edge) $u \notin I$, $v \in I$, and
    $\ind_{M_2}\bigl((I \setminus \{v\}) \cup \{u\}\bigr)$ (equivalently,
    $v \in \fc_{M_2}(I, u) \setminus \{u\}$).
\end{itemize}
Let \texttt{Reachable E} denote the reflexive--transitive closure of $E$, and
let \texttt{IsAugPath M1 M2 I p} state that $p$ is a non-empty directed path
from some $s \in X_1$ to some $t \in X_2$. Lemma
\texttt{exists\_augPath\_iff\_reachable} proves that an augmenting path exists
if and only if some $t \in X_2$ is reachable from some $s \in X_1$.

\begin{theorem}[Weak Duality, \texttt{weak\_duality}]
For every common independent set $I$ of $M_1, M_2$ and every subset
$U \subseteq \mathrm{Fin}\,n$,
\[
  |I| \;\le\; r_1(U) + r_2(E \setminus U).
\]
\end{theorem}

\begin{proof}
The sets $I \cap U$ and $I \setminus U$ are independent in $M_1$ and $M_2$ and
contained in $U$ and $E \setminus U$, respectively, so
$|I| = |I \cap U| + |I \setminus U| \le r_1(U) + r_2(E \setminus U)$.
\end{proof}

\begin{theorem}[Dual Certificate from No Augmenting Path,
\texttt{no\_path\_implies\_dual\_witness}]
Suppose $I$ is a common independent set of $M_1, M_2$ and no vertex in $X_2$
is reachable from $X_1$ in $D_{M_1,M_2}(I)$. Define
\[
  U := \bigl\{v \in \mathrm{Fin}\,n \;\big|\;
  \exists t \in X_2,\; \mathrm{Reachable}(v, t)\bigr\}.
\]
Then $r_1(U) = |I \cap U|$, $r_2(E \setminus U) = |I \setminus U|$, and hence
$|I| = r_1(U) + r_2(E \setminus U)$.
\end{theorem}

\begin{proof}
By \texttt{rank\_eq\_card\_of\_maximal}, it suffices to show that no element
outside $I$ can be added to $I \cap U$ in $M_1$ or to $I \setminus U$ in $M_2$:
\begin{itemize}
  \item Take $x \in U \setminus I$. Because $x$ reaches $X_2$ and no path goes
    from $X_1$ to $X_2$, we have $x \notin X_1$, so $\neg \ind_{M_1}(I \cup \{x\})$.
    Every $y \in \fc_{M_1}(I, x) \setminus \{x\}$ yields an $M_1$-edge
    $y \to x$, hence $y$ also reaches $X_2$, so $y \in I \cap U$. Thus
    $\fc_{M_1}(I, x) \subseteq (I \cap U) \cup \{x\}$, proving
    $\neg \ind_{M_1}((I \cap U) \cup \{x\})$.
  \item Take $x \in (E \setminus U) \setminus I$. Since $X_2 \subseteq U$, we
    have $x \notin X_2$, so $\neg \ind_{M_2}(I \cup \{x\})$. No
    $y \in \fc_{M_2}(I, x) \setminus \{x\}$ can lie in $U$, for otherwise the
    $M_2$-edge $x \to y$ would place $x \in U$, a contradiction. Thus
    $\fc_{M_2}(I, x) \subseteq (I \setminus U) \cup \{x\}$, proving
    $\neg \ind_{M_2}((I \setminus U) \cup \{x\})$.
\end{itemize}
Summing gives $r_1(U) + r_2(E \setminus U) = |I \cap U| + |I \setminus U| = |I|$.
\end{proof}

\section{Chordless Augmenting Path Flip and Min--Max Duality}

\subsection{Properties of Shortest Augmenting Paths}

An augmenting path $p$ is \emph{shortest} (\texttt{IsShortestAugPath}) if
$|p| \le |q|$ for every augmenting path $q$. Existence follows from the
well-ordering of $\mathbb{N}$ (\texttt{exists\_shortest\_augPath}).
Splicing contradictions establish six structural properties
(\texttt{shortest\_augPath\_props}):
\begin{enumerate}
  \item Odd length: $|p| = 2k + 1$ for some $k \in \mathbb{N}$.
  \item Distinct vertices: $p$ is duplicate-free (\texttt{p.Nodup}).
  \item Parity alternation: $p[i] \notin I$ for even $i$ and $p[i] \in I$ for
    odd $i$.
  \item Unique source: $p[i] \notin X_1$ for all $i > 0$.
  \item Unique sink: $p[i] \notin X_2$ for all $i < 2k$.
  \item Chordlessness: no exchange edge $(p[i], p[j])$ exists for any
    $i + 1 < j$.
\end{enumerate}

\subsection{The Triangular Unique Matching Lemma}

The key combinatorial step showing that flipping a chordless path preserves
independence in \emph{both} matroids is unified by a single inductive lemma
parameterized by lists $xs = [x_1, \ldots, x_k]$ and $ys = [y_1, \ldots, y_k]$.
Define \texttt{replaceList A xs ys} by sequentially replacing $y_i$ with $x_i$.

\begin{lemma}[Unique Matching Lemma, \texttt{unique\_matching\_indep}]
Let $M$ be a finite matroid, let $I_{\mathrm{base}}$ and $I_{\mathrm{cur}}$ be
independent sets, and let $xs, ys$ be duplicate-free lists of equal length $k$
with $xs \cap I_{\mathrm{base}} = xs \cap I_{\mathrm{cur}} = \emptyset$ and
$ys \subseteq I_{\mathrm{base}} \cap I_{\mathrm{cur}}$. Assume:
\begin{enumerate}
  \item for every $x \in xs$, $\neg \ind_M(I_{\mathrm{base}} \cup \{x\})$ and
    $\fc_M(I_{\mathrm{base}}, x) \subseteq I_{\mathrm{cur}} \cup \{x\}$;
  \item for every $i < k$,
    $\ind_M\bigl((I_{\mathrm{base}} \setminus \{y_i\}) \cup \{x_i\}\bigr)$;
  \item for every $j < i < k$,
    $\neg \ind_M\bigl((I_{\mathrm{base}} \setminus \{y_j\}) \cup \{x_i\}\bigr)$.
\end{enumerate}
Then \texttt{replaceList I\_cur xs ys} is independent in $M$.
\end{lemma}

\begin{proof}
Induct on $k$. For $k = 0$ the claim is $\ind_M(I_{\mathrm{cur}})$. For
$xs = x :: xs'$ and $ys = y :: ys'$, condition~(1) and uniqueness of
fundamental circuits imply
$\fc_M(I_{\mathrm{cur}}, x) = \fc_M(I_{\mathrm{base}}, x)$. Condition~(2) at
$i = 0$ places $y \in \fc_M(I_{\mathrm{base}}, x)$, so Strong Exchange yields
that $I_{\mathrm{next}} := (I_{\mathrm{cur}} \setminus \{y\}) \cup \{x\}$ is
independent in $M$. For every remaining $x_i \in xs'$ ($i \ge 1$),
condition~(3) with $j = 0 < i$ guarantees
$y \notin \fc_M(I_{\mathrm{base}}, x_i)$, hence
$\fc_M(I_{\mathrm{base}}, x_i) \subseteq I_{\mathrm{next}} \cup \{x_i\}$.
The inductive hypothesis applied to $(I_{\mathrm{next}}, xs', ys')$ finishes
the proof.
\end{proof}

\begin{theorem}[Chordless Augmentation, \texttt{augment\_along\_chordless\_path}]
If $I$ is a common independent set of $M_1, M_2$ and $p$ is a shortest
augmenting path in $D_{M_1,M_2}(I)$, then $I' := I \sd V(p)$ satisfies
$\ind_{M_1}(I')$, $\ind_{M_2}(I')$, and $|I'| = |I| + 1$.
\end{theorem}

\begin{proof}
Write $p = [x_0, y_1, x_1, \ldots, y_k, x_k]$ with $x_0 \in X_1$ and
$x_k \in X_2$.
\begin{itemize}
  \item For $M_1$, apply \texttt{unique\_matching\_indep} with
    $I_{\mathrm{base}} = I$, $I_{\mathrm{cur}} = I \cup \{x_0\}$ (independent
    since $x_0 \in X_1$), $xs_1 = [x_1, \ldots, x_k]$, and
    $ys_1 = [y_1, \ldots, y_k]$. Each $M_1$-edge $y_i \to x_i$ supplies the
    diagonal condition; for $j < i$, an $M_1$-edge $y_j \to x_i$ would be a
    chord from position $2j - 1$ to position $2i$, forbidden by chordlessness.
  \item For $M_2$, apply the \emph{exact same lemma} with
    $I_{\mathrm{base}} = I$, $I_{\mathrm{cur}} = I \cup \{x_k\}$ (independent
    since $x_k \in X_2$), and the reversed lists
    $xs_2 = [x_{k-1}, \ldots, x_0]$ and $ys_2 = [y_k, \ldots, y_1]$. Each
    $M_2$-edge $x_i \to y_{i+1}$ supplies the diagonal condition; for $j < i$,
    the element $xs_2[i]$ precedes $ys_2[j]$ by at least two steps along $p$,
    so an $M_2$-edge between them would be a forbidden chord.
\end{itemize}
Both calls produce $I \sd V(p)$, and \texttt{card\_replaceList} gives
$|I'| = |I \cup \{x_0\}| = |I| + 1$.
\end{proof}

\subsection{Edmonds' Matroid Intersection Theorem}

\begin{theorem}[Edmonds' Matroid Intersection Theorem,
\texttt{matroid\_intersection\_minmax}]
For any two finite matroids $M_1, M_2$ on $\mathrm{Fin}\,n$, there exist a
common independent set $I$ and a subset $U \subseteq \mathrm{Fin}\,n$ such that:
\begin{enumerate}
  \item $\ind_{M_1}(I)$ and $\ind_{M_2}(I)$;
  \item $|I| = r_1(U) + r_2(E \setminus U)$;
  \item for every common independent set $J$, $|J| \le |I|$;
  \item for every subset $V \subseteq \mathrm{Fin}\,n$,
    $|I| \le r_1(V) + r_2(E \setminus V)$.
\end{enumerate}
\end{theorem}

\begin{proof}
First prove \texttt{exists\_optimal\_pair} by strong induction on $d = n - |I|$
starting from $I = \emptyset$. If no augmenting path exists in
$D_{M_1,M_2}(I)$, \texttt{no\_path\_implies\_dual\_witness} supplies $U$ with
$|I| = r_1(U) + r_2(E \setminus U)$. Otherwise, take a shortest augmenting path
$p$, augment to $I' = I \sd V(p)$ with $|I'| = |I| + 1 \le n$, and apply the
inductive hypothesis to $d' = n - |I'| < d$. Clauses~(3) and~(4) then follow
immediately from \texttt{weak\_duality}.
\end{proof}

\section{Partition Matroids, K\H{o}nig's Theorem, and Concrete Witness}

\subsection{Partition Matroids}

Given a coloring $c : \mathrm{Fin}\,n \to \mathrm{Fin}\,k$, define the image
$\mathrm{colorImage}(c, S) = \{c(e) \mid e \in S\}$ and predicate
$\mathrm{ColorInj}(c, I)$ stating that $c$ is injective on $I$. We verify that
\texttt{partitionMatroid c} satisfies all three matroid axioms (exchange holds
by counting color images) and establish the exact rank formula
(\texttt{partitionMatroid\_rank}):
\[
  \rk_{\mathrm{partitionMatroid}(c)}(S) \;=\; |\mathrm{colorImage}(c, S)|.
\]

\subsection{K\H{o}nig's Theorem}

A finite bipartite graph $G$ (\texttt{BipGraph L R E}) consists of endpoint
maps $\mathrm{src} : \mathrm{Fin}\,E \to \mathrm{Fin}\,L$ and
$\mathrm{dst} : \mathrm{Fin}\,E \to \mathrm{Fin}\,R$. A set of edges $M$ is a
\emph{matching} if it is commonly independent in
$M_1 = \mathrm{partitionMatroid}(\mathrm{src})$ and
$M_2 = \mathrm{partitionMatroid}(\mathrm{dst})$. A pair $(V_L, V_R)$ is a
\emph{vertex cover} if every edge $e$ satisfies $\mathrm{src}(e) \in V_L$ or
$\mathrm{dst}(e) \in V_R$.

\begin{corollary}[K\H{o}nig's Theorem,
\texttt{konig\_from\_matroid\_intersection}]
For every finite bipartite graph $G$, there exist a matching $M$ and a vertex
cover $(V_L, V_R)$ such that $|M| = |V_L| + |V_R|$, every matching $M'$
satisfies $|M'| \le |M|$, and every vertex cover $(V_L', V_R')$ satisfies
$|M| \le |V_L'| + |V_R'|$.
\end{corollary}

\begin{proof}
Apply \texttt{matroid\_intersection\_minmax} to $M_1, M_2$ to obtain $(M, U)$.
Set $V_L = \mathrm{colorImage}(\mathrm{src}, U)$ and
$V_R = \mathrm{colorImage}(\mathrm{dst}, E \setminus U)$. Every edge lies in
$U$ or $E \setminus U$, so $(V_L, V_R)$ is a vertex cover, and the partition
matroid rank formula gives $|M| = r_1(U) + r_2(E \setminus U) = |V_L| + |V_R|$.
For any matching $M'$ and vertex cover $(V_L', V_R')$, setting
$U' = \{e \mid \mathrm{src}(e) \in V_L'\}$ and applying \texttt{weak\_duality}
yields $|M'| \le |V_L'| + |V_R'|$.
\end{proof}

\subsection{Kernel-Verified 6-Edge Witness}

Section~9 instantiates a concrete bipartite graph \texttt{witnessGraph} on
$L = 4$, $R = 4$, $E = 6$ with edges
\[
  e_0 = (0, 0),\quad e_1 = (0, 1),\quad e_2 = (1, 1),\quad
  e_3 = (2, 1),\quad e_4 = (0, 2),\quad e_5 = (3, 3).
\]
Using kernel reduction (\texttt{decide}, with no \texttt{native\_decide}),
\texttt{witness\_minmax\_optimal} verifies that:
\begin{itemize}
  \item $M = \{e_0, e_2, e_5\}$ is a valid matching of cardinality $3$;
  \item $V_L = \{0, 3\}$, $V_R = \{1\}$ is a valid vertex cover of cardinality
    $2 + 1 = 3$;
  \item for $U = \{e_0, e_1, e_4, e_5\}$, $r_1(U) = 2$ and
    $r_2(E \setminus U) = 1$;
  \item every matching $M'$ of \texttt{witnessGraph} satisfies $|M'| \le 3$.
\end{itemize}

\section{Verification Summary and Axiom Audit}

The source file \texttt{MatroidIntersection.lean} (2{,}301 lines, 104{,}640
bytes) has zero imports, zero \texttt{sorry}, zero \texttt{admit}, zero custom
axioms, zero \texttt{native\_decide}, and zero \texttt{unsafe} declarations.
It compiles cleanly under
\begin{quote}
\small\raggedright\ttfamily
Lean (version 4.37.1, arm64-apple-darwin24.6.0,\\
commit 6be762c4573d467cf3159beda61a8e74cc269a36, Release)
\end{quote}
with exit code~0, zero errors, and zero warnings.

Table~\ref{tab:axioms} reproduces the exact \texttt{\#print axioms} audit
recorded in \texttt{anc/verification.log} (timestamp
\texttt{2026-12-29T05:07:14Z}) across 30 key declarations spanning all nine
sections. Every audited declaration depends exclusively on the three standard
Lean axioms: \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. (The file itself contains no \texttt{\#print axioms}
commands; the audit was run by piping the file together with the audit
queries into \texttt{lean --stdin}.)

\begin{table}[ht]
\centering
\scriptsize
\begin{tabular}{@{}llc@{}}
\toprule
Declaration (in \texttt{MatroidIntersection}) & Section & Standard axioms used \\
\midrule
\texttt{FinSet.card\_insert\_of\_not\_mem} & 1 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinSet.card\_erase\_of\_mem} & 1 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinSet.card\_union\_add\_inter} & 1 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinSet.card\_sdiff\_add\_inter} & 1 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinSet.card\_swap} & 1 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinSet.eq\_of\_subset\_card\_ge} & 1 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinMatroid.exists\_basis} & 2 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinMatroid.rank\_mono} & 2 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinMatroid.rank\_insert\_le} & 2 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinMatroid.indep\_iff\_rank\_eq} & 2 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinMatroid.extend\_to\_basis} & 2 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinMatroid.rank\_eq\_card\_of\_maximal} & 2 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{FinMatroid.rank\_submodular} & 2 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{fundCircuit\_strong\_exchange} & 3 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{exists\_circuit\_subset} & 3 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{fundCircuit\_isCircuit} & 3 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{fundCircuit\_unique} & 3 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{circuit\_elimination} & 3 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{exists\_augPath\_iff\_reachable} & 4 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{weak\_duality} & 5 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{no\_path\_implies\_dual\_witness} & 5 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{exists\_shortest\_augPath} & 6 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{unique\_matching\_indep} & 6 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{augment\_along\_chordless\_path} & 6 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{exists\_optimal\_pair} & 7 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{matroid\_intersection\_minmax} & 7 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{partitionMatroid} & 8 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{partitionMatroid\_rank} & 8 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{konig\_from\_matroid\_intersection} & 8 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\texttt{witness\_minmax\_optimal} & 9 & \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Axiom audit for 30 key declarations in \texttt{MatroidIntersection.lean}
matching \texttt{anc/verification.log}. Summary: 30/30 use only the standard
axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound};
0 use custom axioms, \texttt{sorryAx}, or \texttt{Lean.ofReduceBool}.}
\label{tab:axioms}
\end{table}

\section{Limitations and Future Work}

Two design choices delimit the scope of the present formalization:
\begin{itemize}
  \item \emph{Classical maximization.} The rank function, \texttt{propBool},
    and shortest-path selection rely on \texttt{Classical.propDecidable},
    making \texttt{exists\_optimal\_pair} existential rather than directly
    executable. A natural extension is to add a computable BFS-based
    augmenting-path solver for decidable matroids together with a proof of
    $O(n^3 r)$ termination in independence-oracle queries.
  \item \emph{Weighted intersection.} Extending the formalization to
    maximum-weight matroid intersection via dual-weight potentials and
    negative-cycle detection in the weighted exchange graph is a direct next
    step, along with graphic matroids (yielding Nash-Williams' arboricity and
    Edmonds' branching theorem).
\end{itemize}

\section*{AI Disclosure}

This manuscript and its accompanying Lean~4.37.1 formalization
(\texttt{MatroidIntersection.lean}) were generated by Google Gemini
(Antigravity) and machine-checked by the Lean~4.37.1 kernel (Lean FRO). No
human authorship is claimed; the submission is contributed by Jaden Wong. All
30 audited declarations passed independent kernel checking with exit code~0,
zero warnings, and standard Lean axioms only (see
\texttt{anc/verification.log}).

\end{document}